\documentclass[12pt,a4paper,twoside]{article}
\usepackage[margin=33mm,top=27mm,bottom=27mm,headheight=15pt,headsep=21pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,xcolor,fancyhdr,microtype,tikz,needspace}
\usepackage[font=small,labelfont={bf,color=teal},labelsep=period]{caption}
\usepackage{hyperref}
\definecolor{ink}{HTML}{172432}
\hypersetup{colorlinks=true,urlcolor=teal,linkcolor=teal,citecolor=teal,
  pdfdisplaydoctitle=true,bookmarksnumbered=true}
\definecolor{blue}{HTML}{183653}
\definecolor{teal}{HTML}{006B61}
\definecolor{sand}{HTML}{F6E9CA}
\definecolor{ochre}{HTML}{AB561D}
\definecolor{ice}{HTML}{E1F1EE}
\definecolor{sky}{HTML}{E2EBF4}
\fancyhfoffset[L,R]{3mm}
\fancypagestyle{opening}{%
  \fancyhead[L]{\fontsize{12}{12}\selectfont\bfseries\color{blue}Adam Henriksson}}
\AddToHook{env/proof/before}{\par\Needspace{4\baselineskip}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}%
  {-2.8ex \@plus -.7ex \@minus -.2ex}{1.15ex \@plus .2ex}%
  {\normalfont\large\sffamily\bfseries\color{blue}\raggedright}}
\renewcommand\@seccntformat[1]{\csname the#1\endcsname.\hspace{.8em}}
\makeatother
\newcommand{\hd}[2]{\par\Needspace{7\baselineskip}\section{#2}\label{sec:#1}}
\newcommand{\lead}[1]{\par\Needspace{4\baselineskip}\medskip\noindent\textbf{\color{blue}#1}\enspace}
\newcommand{\R}{\mathbb R}
\newcommand{\ab}[1]{\lvert #1\rvert}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\mst}{\operatorname{mst}}
\newcommand{\rat}{\frac{2}{\sqrt3}}
\newcommand{\figline}[2]{\caption{#2}\label{fig:#1}}
\newtheoremstyle{principal}
  {10pt plus 2pt minus 1pt}{10pt plus 2pt minus 1pt}
  {\itshape}{}{\bfseries\color{blue}}{.}{\newline}{}
\theoremstyle{principal}
\newtheorem{thm}{Theorem}
\theoremstyle{plain}
\AddToHook{env/thm/before}{\par\Needspace{8\baselineskip}}
\AddToHook{env/lem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/prop/before}{\par\Needspace{5\baselineskip}}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\turn}[3]{[#1,#2,#3]}
\newcommand{\lam}{\tfrac{\sqrt3}{2}}
\newcommand{\lean}[1]{\texttt{\small #1}}
\newcommand{\dotp}[2]{\langle #1,#2\rangle}
\hypersetup{unicode=true,
  pdftitle={The Steiner ratio of the Euclidean plane is \unichar{8730}3/2},
  pdfsubject={A proof of the Gilbert--Pollak conjecture},
  pdfauthor={Adam Henriksson}}
\begin{document}
\color{ink}
\thispagestyle{opening}
\vspace*{12pt}
\begingroup
  \setlength{\parskip}{0pt}
  \centering\normalfont\upshape
  \linespread{1}\selectfont
  {\fontsize{24.5}{30}\selectfont\bfseries\boldmath\color{blue}The Steiner ratio of the\\
   Euclidean plane is \(\sqrt{3}/2\)\par}
  \vspace{14pt}
  {\fontsize{16}{19}\selectfont\mdseries\upshape\color{blue}A proof of the Gilbert--Pollak conjecture\par}
\endgroup
\vspace{40pt}
\begingroup
  \fontsize{11.5}{14.25}\selectfont
  \noindent\textbf{\color{blue}Abstract.}\enspace
Gilbert and Pollak conjectured that for any finite set of at least
two points in the plane the length of a Steiner minimal tree is at
least \(\sqrt{3}/2\) times that of a minimum spanning tree.
We present a computer-assisted proof, verified in Lean~4.
The results have not been independently reviewed.
We first prove an inequality for a triangulated disk with some or all of
its boundary vertices marked. In the spanning tree on the marks, the
weight of an edge is the least \(r\) for which a chain of vertices with
steps of length at most \(r\) joins its ends. The chain may use unmarked
vertices. If the inequality fails, we choose an extremal
counterexample and show that its vertices lie on a triangular lattice
when the disk is developed in the plane. A lattice estimate rules
this out even when several marks have the same image. Finally we
lift a planar tree to such a disk, one edge at a time.\par
\endgroup

\hd{1}{Introduction}
Two sides of an equilateral triangle of side 1 form a minimum spanning
tree on its vertices. The length of this tree is 2. If we allow a
fourth vertex at the centre of the triangle, we can join it to the
three vertices and obtain a tree of length \(\sqrt3\). Gilbert and
Pollak~\cite{gp} conjectured that no finite set of points in the plane
admits a greater proportional saving.

Let \(P\) be a finite nonempty set of points in a metric space \(X\).
We call the points of \(P\) \emph{terminals}. Write \(M_X(P)\) for
the length of a minimum spanning tree on \(P\), where the length of
an edge is the distance between its ends. In the Steiner problem we
may use additional vertices. The infimum of the resulting lengths is
\[
 S_X(P)=\inf\{M_X(Q):P\subseteq Q\subseteq X,\ Q\text{ finite}\}.
\]
Equivalently we may take the infimum over all finite connected
networks containing the terminals as vertices, since each such network
contains a spanning tree of no greater length.

For a space \(X\) with at least two points, the \emph{Steiner ratio}
is the infimum of \(S_X(P)/M_X(P)\) over finite \(P\subseteq X\)
with \(\card P\ge2\).
\begin{thm}[Euclidean Steiner ratio]\label{plane}
Every finite \(P\subset\R^2\) of at least two points satisfies
\[
 M_{\R^2}(P)\le \rat\,S_{\R^2}(P).
\]
Equality holds for every equilateral triangle of positive side length.
Consequently the minimum of \(S_{\R^2}(P)/M_{\R^2}(P)\) is \(\sqrt3/2\).
\end{thm}

One way of estimating the saving is to look at small parts of a
Steiner minimal tree. In 1983 Du and Hwang~\cite{dh83} proved a lower
bound of \(0.8\) for the ratio. Chung and Graham~\cite{cg} raised the
bound to \(0.824\) in 1985. Using the method of Du and Hwang,
Ke et al.~\cite{ke} and Tomar~\cite{tomar} reported lower bounds of
\(0.8559\) and \(0.8564\), respectively.

We use another idea of Du and Hwang~\cite{dh}, who sought to reduce
the problem to the triangular lattice. They associate a polygon
with a Steiner tree and consider spanning trees drawn inside it.
A difficulty arises when the Steiner tree splits at a terminal.
The polygon for one part can extend beyond the original polygon.
An edge of a spanning tree for that part may then lie outside the
original polygon. See Ivanov and Tuzhilin~\cite[pp.~65--66]{immersed} and
de Wet~\cite[Section~6.4, Figure~13]{dewet}. The gap is also
discussed in \cite{innami,it}.

We follow de Wet~\cite[Chapter~7]{dewet} in working on a surface
and measuring distances within it. We make two changes. We allow
some vertices to be unmarked, and we compute the cost of joining
two marks by allowing chains through \emph{all} the vertices. When
the tree splits, we keep the same surface for both parts and change
only the marks. The terminal at which the tree splits is marked in both.

\lead{The marked disk inequality.}
By a \emph{flat polygonal disk} we mean an abstract triangulated
polygon \(X\) with all its vertices on the boundary and a Euclidean
triangle for each face. Common sides are glued isometrically. Distances are measured
in the disk. If we draw the faces in the plane, placing adjacent faces
on opposite sides of their common edge, we obtain the
\emph{development} \(p\colon X\to\R^2\). The triangles may overlap.
We write \(V\) for the set of vertex labels and \(p_i=p(i)\) for
the image of \(i\). Distinct labels may have the same image, and
boundary angles may exceed \(2\pi\). We also allow a segment with
its two ends and the degenerate presentations of Section~\ref{sec:2}.

Let \(d\) be a metric or pseudometric on a finite set \(V\).
For \(i\ne j\) we minimize the length of the longest step in a
chain of vertices from \(i\) to \(j\). This gives the bottleneck distance
\begin{equation}\label{bottle}
 b_V(i,j)=\min_{i=v_0,\ldots,v_h=j}\ 
      \max_{1\le l\le h} d(v_{l-1},v_l),\qquad b_V(i,i)=0 .
\end{equation}
For example, if \(V=\{0,1,2\}\subset\R\) and only 0 and 2 are marked,
then \(b_V(0,2)=1\) by the chain \(0,1,2\). If we had discarded
the unmarked vertex 1 before computing the bottleneck distance, we
would have obtained 2.

\Needspace{6\baselineskip}
Let \(\mst(P,b)\) be the minimum cost of a spanning tree on \(P\)
with edge weights \(b\). For a disk \(X\) and a set \(P\subseteq V\)
of marks we use the intrinsic distances \(d_X(i,j)\) in
\eqref{bottle} and put
\[
 B_X(P)=\mst(P,b_V|_{P\times P}).
\]
Thus we compute \(b_V\) on the whole vertex set before restricting it
to \(P\). We use the same notation for any metric space \(X\) with a
specified finite set of labels \(V\). If several labels represent the
same point, \(M_X(P)\) and \(S_X(P)\) refer to the set of points they
represent. All three costs are zero for the empty set or a singleton.

\begin{thm}[Marked disk inequality]\label{disk}
Let \(X\) be a flat polygonal disk with its intrinsic distance.
For a degenerate presentation we use the pseudometric
\eqref{walk} and identify points at distance zero. For every set
of marks \(P\subseteq V\),
\begin{equation}\label{target}
 B_X(P)\le \rat\,S_X(P).
\end{equation}
\end{thm}

If all vertices are marked, \(B_X(V)=M_X(V)\), as we show below.
Thus \(M_X(V)\le (2/\sqrt3)S_X(V)\). This is the inequality considered by
de Wet~\cite[Conjecture~7.6]{dewet} for his surfaces. In
Sections~\ref{sec:3}--\ref{sec:6} we prove Theorem~\ref{disk}.
In Sections~\ref{sec:7} and~\ref{sec:8} we construct the disk needed
for Theorem~\ref{plane}. A terminal may then occur at several vertices,
of which only one need be marked.

\hd{2}{Bottleneck distances and intrinsic geometry}

\lead{Bottleneck distances.}
The distance \(b_V\) in \eqref{bottle} is the one used in single
linkage clustering. Its relation to minimum spanning trees was studied
by Gower and Ross~\cite{gr}. Concatenating chains proves the strong
triangle inequality for \(b_V\). A chain of one step gives \(b_V\le d\).
In fact \(b_V\) is the greatest ultrametric bounded above by \(d\),
where we allow distinct labels to have distance zero. Any such
ultrametric is bounded by the maximum step of every chain in
\eqref{bottle}. We shall also use the cut formula, for \(i\ne j\),
\[
 b_V(i,j)=\max_{i\in U,\ j\notin U}\ \min_{x\in U,\ y\notin U}d(x,y).
\]
Every chain from \(i\) to \(j\) crosses every cut separating them.
For the reverse inequality let \(U\) consist of the vertices reachable
from \(i\) by steps strictly shorter than \(b_V(i,j)\). Then
\(j\notin U\), and every step out of \(U\) has length at least
\(b_V(i,j)\).

For an ultrametric \(b\), a nonempty \(P\) and a new label \(x\), one has
\begin{equation}\label{insert}
 \mst(P\cup\{x\},b)=\mst(P,b)+\min_{y\in P} b(x,y).
\end{equation}
One inequality follows by adding a cheapest edge. For the other, in a
tree on \(P\cup\{x\}\) contract a shortest edge \(xy\) incident to \(x\).
Reattaching each other neighbour \(z\) of \(x\) to \(y\) costs at most
\(\max\{b(x,y),b(x,z)\}=b(x,z)\). This~proves~\eqref{insert}.
In particular, once one vertex is marked, adding a mark increases
\(B_X\) strictly if its distance from every old mark is positive.

To see that \(B_X(V)=M_X(V)\), apply Prim's algorithm~\cite{prim}
with the distances \(d\). At each step let \(ij\) be a shortest edge
from the current tree to a vertex outside it, of length \(l\). The cut formula gives \(b_V(u,v)\ge l\)
for every pair \(u,v\) across this cut, and \(b_V(i,j)\le d(i,j)=l\).
Thus the same choices give a minimum spanning tree of the same length
for both sets of weights.

\lead{Changes of marks.}
If \(P_1\cap P_2\ne\varnothing\),
the union of two trees gives
\begin{equation}\label{split}
 B_X(P_1\cup P_2)\le B_X(P_1)+B_X(P_2).
\end{equation}
Also, a nonexpansive map \(f\) from \emph{all} the labels of \(X\) to
the labels of \(Y\) satisfies
\begin{equation}\label{map}
 B_Y(f(P))\le B_X(P).
\end{equation}
Indeed, no step of a chain increases in length under \(f\).
We can therefore map a spanning tree on the marks
to \(Y\) and discard redundant edges.

In particular, we may identify labels at distance zero, marking the
resulting label if any of them was marked. This leaves \(S_X\)
unchanged. For \(B_X\) the identification gives one inequality
by \eqref{map}. For the reverse inequality choose one representative
of each class, choosing a marked one whenever possible. Distances
between representatives are the quotient distances, so \eqref{map}
applies in this direction as well. Join each remaining mark to its
representative by an edge of weight zero.

\begin{lem}[Gluing at one point]\label{glue}
Let \(X\) be the union, with the path metric, of two compact geodesic
spaces \(X_1,X_2\) meeting only at \(z\). Let \(V_1,V_2\) be finite sets
of labels in the two spaces, with a common label for \(z\).
If \eqref{target} holds for every marking of each piece, it holds for
every marking of the union. We may repeat this construction, attaching
one piece at a time at a single vertex.
\end{lem}
\begin{proof}
After identifying labels at distance zero we may assume that the
labels are distinct points. If \(P\subseteq V_1\), collapsing \(X_2\)
to \(z\) gives
\(S_{X_1}(P)\le S_X(P)\). Inclusion gives \(B_X(P)\le B_{X_1}(P)\)
by \eqref{map}. The case of \(X_2\) is the same. Otherwise put
\(P_i=P\cap V_i\) and \(Q_i=P_i\cup\{z\}\). Then
\[
 S_X(P)=S_{X_1}(Q_1)+S_{X_2}(Q_2).
\]
Indeed, a path joining marks on opposite sides must pass through
\(z\). Realize each edge of a network by a shortest path and subdivide
at \(z\) if necessary. A shortest path with both ends in one piece cannot
make an excursion into the other, since it would have to return to
\(z\). The parts of the network in \(X_1\) and \(X_2\) therefore connect
\(Q_1\) and \(Q_2\), respectively, and their lengths add up to the
original length. Conversely, networks for the \(Q_i\) can be joined
at \(z\). By \eqref{insert},
\eqref{split} and the inclusions of the two pieces,
\[
 B_X(P)\le B_X(P\cup\{z\})\le\sum_{i=1}^2 B_X(Q_i)
 \le\sum_{i=1}^2 B_{X_i}(Q_i)\le\rat S_X(P).\qedhere
\]
\end{proof}

\lead{Presentations and limits.}
For a segment we use its ordinary distance. Otherwise fix a triangulation
of the abstract polygon and a cyclic order on \(V\). For points in the
plane put
\(\turn ABC=\det(B-A,C-A)\).
A presentation assigns \(p_i\in\R^2\) to each label, subject to
\(\turn{p_i}{p_j}{p_k}\ge0\) on each cyclically ordered face \(ijk\).
It is \emph{positive} if all these inequalities are strict. A point of
the abstract disk is a vector of nonnegative barycentric coordinates
summing to one and supported on a face. Its development is
\(p(x)=\sum_i x_i p_i\).

A walk from \(x\) to \(y\) is a finite sequence of points starting
at \(x\) and ending at \(y\) in which successive points lie in a
common face. We put
\begin{equation}\label{walk}
 d_X(x,y)=\inf_{x=x_0,\ldots,x_k=y}
          \sum_{\nu=1}^k\ab{p(x_\nu)-p(x_{\nu-1})},
\end{equation}
where the infimum is over all such walks. The triangle inequality
in the plane gives
\(\ab{p(x)-p(y)}\le d_X(x,y)\), with equality in a common face.
We identify points at distance zero. Two labels with the same planar
image need not be identified.

\lead{Shortest paths.}
If the polygon has \(F\) faces, the infimum in \eqref{walk}
is attained by a walk with at most \(F\) steps, even when some
faces are degenerate.

To see this, choose a face for each step. If a face occurs twice,
replace the part from the beginning of its first step to the end of
its last step by a single step in that face. The triangle inequality
in the plane shows that the length cannot increase. There are only
finitely many lists of faces without repetitions. For a fixed list
\(T_1,\ldots,T_k\) we need \(x\in T_1\), \(y\in T_k\) and a point
of \(T_j\cap T_{j+1}\) at each change of face. Whenever these choices
are possible the sum in \eqref{walk} is continuous on a nonempty
product of compact sets. Taking the least of the resulting minima
proves the assertion.

Join the ends of each step by the segment in barycentric coordinates.
Its development is a segment of the prescribed length, and a step
of length zero gives a single point in the quotient. Every subpath
is shortest, since otherwise we could shorten the walk. Thus the
quotient is geodesic. It is also compact, being the union of the
continuous images of the finitely many closed faces.

\lead{Straight segments.}
Suppose now that the presentation is positive. Each face develops
injectively, so every step of a minimizing walk of length zero is
constant. Hence the intrinsic distance separates the abstract points.
It gives the usual topology of the disk, since the identity from the
abstract disk to the metric disk is a continuous bijection from a
compact space to a Hausdorff space. Continuity holds on each closed
face and hence on their finite union.

At an interior point of a face take a small open disk in its image.
At a point inside an edge take a disk about its image small enough
to miss the other sides of the incident faces. An interior edge gives
two half-disks on opposite sides of its line, and a boundary edge
gives just one half-disk. In each case we use only the indicated
faces, even if other faces develop over the same region. The chart
is an isometry for the distance in the whole disk. Indeed, the segment
between any two image points lifts in the chart, while development
bounds the length of every other path from below.

Parametrize a nonconstant shortest path by arclength. If its open
part contains no label, it develops locally to straight segments
in these charts. Their unit directions agree on overlaps, so the
direction is constant on the open interval. Continuity gives the
same segment up to the endpoints. If instead the path meets a label
in its open part, that label differs from both ends since a shortest
path cannot return to a point. Thus for any \(x,y\) either
\(d_X(x,y)=\ab{p(x)-p(y)}\), or some label \(i\) distinct from both ends
satisfies
\begin{equation}\label{through}
 d_X(x,y)=d_X(x,i)+d_X(i,y).
\end{equation}
For the general theory of gluing along convex sets see Bridson and
Haefliger~\cite[Chapter~II.11]{bh}.

\lead{Steiner minima.}
In a compact geodesic space the infimum defining \(S_X(P)\) is
attained. For \(m=\card P\ge2\), delete cycles, prune unmarked leaves
and suppress unmarked vertices of degree two. If \(k\) unmarked
vertices remain, then \(m+3k\le2(m+k-1)\) by the degree sum. Hence
\(k\le m-2\). There are only finitely many tree types to consider
and for each the length is a continuous function of the additional
vertices on a compact set. We may allow edges of length zero, in
particular when marks coincide in the quotient.

\lead{Continuity.}
Return to arbitrary presentations of a fixed triangulation. Suppose
we move each \(p_i\) by at most \(\epsilon\). A point with fixed
barycentric coordinates moves in the plane by at most \(\epsilon\),
so the length of a step changes by at most \(2\epsilon\). Test a
shortest walk with at most \(F\) steps in the new presentation and
then interchange the two presentations. The two distances between
any fixed abstract points differ by at most \(\eta=2F\epsilon\).
This comparison takes place before identifying points at distance
zero, so the identifications may change.

For \(m\ge2\) a reduced tree has at most \(2m-3\) edges. Choose
abstract representatives of its vertices, keeping each mark at
its own label. Coincident marks can be joined by edges of length
zero. Testing a minimizing tree in the other presentation in both
directions bounds the change in \(S_X(P)\) by \((2m-3)\eta\).
The largest step of any fixed chain changes by at most \(\eta\),
so its minimum over chains changes by at most \(\eta\) as well.
A spanning tree on the marks has \(m-1\) edges. Thus \(B_X(P)\)
changes by at most \((m-1)\eta\). For \(m\le1\) both costs vanish.

\hd{3}{Choice of an extremal disk}
Suppose Theorem~\ref{disk} is false. Let \(n\) be the least number of
vertex labels of a counterexample, allowing all markings, triangulations
and presentations. For \(m=\card P\ge1\) we have
\(B_X(P)\le(m-1)S_X(P)\), since the distance between any two marks
is at most \(S_X(P)\). Thus a counterexample has at least three marks
and \(S_X(P)>0\). We may put the first vertex \(p_0\) at the origin and
rescale so that \(S_X(P)=1\).

The condition \(S_X(P)=1\) bounds the distance between any two
marks. It gives no such bound for an unmarked vertex. We first remove
degenerate faces and then show that a vertex farthest in the plane
from a given mark must itself be marked.

\lead{Eliminating degenerate faces.}
We show that by changing the triangulation we can make the presentation
positive without changing the developed vertices, the marks or either
cost. Write \(AB\) for a side, using the same letters for vertices
and their images when there is no ambiguity.

We shall replace one or two faces at a time. Suppose the old and new
pieces, taken by themselves, have isometric metric quotients and the
isometry matches the points of each attaching side at equal fractions
of its length. Then the replacement preserves distances in the whole
disk. Indeed, divide a walk at each passage between the piece and
the rest of the disk. Within the new piece join the corresponding
entry and exit points by a shortest walk. This costs no more than
the old portion. If two representatives of the same point are needed
at a join, a walk of length zero connects them. The reverse replacement
gives the other inequality. The same argument applies to endpoints
inside the piece. When the isometry respects the labels, both costs
are therefore preserved.

We first look for a diagonal of length zero. Cutting along it gives
two smaller polygons. In the quotient the whole diagonal is a single
point, and every walk between the two pieces must pass through it.
An excursion into the other piece can be deleted at no cost. Thus
the quotient is the gluing in Lemma~\ref{glue}. After identifying
the end labels as in Section~\ref{sec:2}, minimality of \(n\) and
Lemma~\ref{glue} exclude this case.

Next suppose that a boundary edge \(AB\) has length zero, with
incident face \(ABC\). The face collapses to the segment from \(A\)
to \(C\). Indeed, a point with barycentric coordinate \(t\) at \(C\)
develops to \((1-t)A+tC\), independently of the other two coordinates.
Thus the points at parameter \(t\) on \(AC\) and \(BC\) are at distance
zero, and the distance between two parameters \(s,t\) is
\(\ab{s-t}\,\ab{A-C}\). Delete the face and identify \(A\) and \(B\).
If both sides carry subpolygons we glue them along this segment
at equal parameters. Their boundary orders along it are opposite.
If only one does, the segment becomes a boundary side. With neither,
only the segment or a point remains. The walk comparison above
and the rule for identifying labels at distance zero preserve both
costs. This contradicts minimality of \(n\).

All sides now have positive length. If a degenerate face remains,
take a longest side \(AB\) among all degenerate faces. Its third
vertex \(C\) lies strictly between \(A\) and \(B\). If \(AB\) is a boundary
side, the face collapses to the two consecutive segments \(AC,CB\).
The pieces attached along them, allowing a segment as a piece, meet
only at \(C\) in the quotient. Each has fewer labels, so again
Lemma~\ref{glue} gives a contradiction.

Otherwise let \(D\) be the opposite vertex across \(AB\). Flip \(AB\)
to \(CD\). If \(ABD\) is nondegenerate, the old pair of faces reduces
to that triangle with \(C\) on its base. The new pair subdivides the
same triangle along \(CD\), with both new orientations positive.

If \(ABD\) is degenerate, maximality of \(\ab{A-B}\) puts \(D\) strictly
between \(A\) and \(B\) as well. Identify \(AB\) with \([0,l]\), and write
\(c,d\) for the coordinates of \(C,D\). Both old faces collapse onto
\([0,l]\) and are glued along the whole interval. The new faces
\(ACD\) and \(BCD\) collapse respectively onto
\[
 [0,\max\{c,d\}]\quad\text{and}\quad[\min\{c,d\},l].
\]
Their intersection is exactly the image of the new diagonal \(CD\),
even when \(c=d\). Thus gluing gives the same interval with its usual
distance. All four outside sides retain their parametrizations and
both new determinants are zero.

In either case the walk comparison applies. The sum of the perimeters
of the degenerate faces strictly decreases. In the first case we lose
one degenerate face. In the second the four outside sides cancel in
the comparison and the decrease is \(2(\ab{A-B}-\ab{C-D})\).
After each flip we check again for zero diagonals and then zero
boundary edges. Only finitely many triangulations are possible at
the fixed positions. Since no reduction in the number of labels is
possible, the procedure ends in a positive presentation.

\begin{lem}[Supporting vertices]\label{caps}
Let \(X\) be a positive counterexample with \(n\) vertices. If a label
\(q\) admits a vector \(w\) such that
\[
  \dotp{w}{p_i-p_q}>0 \quad\text{whenever } p_i\ne p_q,
\]
then \(q\) is marked.
\end{lem}
\begin{proof}
Suppose \(q\) is unmarked. List its neighbours \(a_0,\ldots,a_k\) so
that the incident triangles are \(qa_i a_{i+1}\) in positive order.
Here \(k=1\) is allowed. The rays \(qa_i\) lie in one open half-plane. Measuring their angles
in the corresponding interval of width \(\pi\), we have a strictly
increasing sequence, since each successive pair has positive determinant.
If three consecutive neighbours \(A,B,C\) have \(\turn ABC>0\), the
quadrilateral \(qABC\) is strictly convex. Indeed its two original
triangles have positive orientation, and \(\turn qAC>0\) by the
half-plane condition. Flip \(qB\) to \(AC\). This preserves the metric
and the development, and removes one triangle from the fan at \(q\).
Repeating, we reach a fan with
\[
 \turn{a_{i-1}}{a_i}{a_{i+1}}\le0\qquad (0<i<k).
\]

We claim the opposite path \(g=a_0a_1\cdots a_k\) is a shortest path.
Write \(u_i\) for the unit vector from \(p_{a_i}\) to \(p_{a_{i+1}}\)
and \(L_i\) for the length along \(g\) up to \(a_i\). At each
intermediate vertex \(a_i\) the vector \(p_q-p_{a_i}\) lies strictly to the left of both directions
\(u_{i-1},u_i\). In particular the directions cannot be opposite.
The turn is clockwise or zero, hence
\[
 \dotp{u_i}{p_q-p_{a_i}}\le \dotp{u_{i-1}}{p_q-p_{a_i}} .
\]
Indeed, both angles to \(p_q-p_{a_i}\), measured anticlockwise from
\(u_{i-1}\) and \(u_i\), lie in \((0,\pi)\) and the latter is at least
as large as the former.

For each \(i<k\) define on the whole disk
\(F_i(x)=L_i+\dotp{u_i}{p(x)-p_{a_i}}\).
For \(0<i<k\), both \(F_{i-1}\) and \(F_i\) equal \(L_i\) at \(a_i\).
The preceding inequality gives \(F_i(q)\le F_{i-1}(q)\), so by
linearity \(F_i\le F_{i-1}\) on the whole spoke \(qa_i\).
Each \(F_i\) is 1-Lipschitz since development is nonexpansive.

A path from \(a_0\) to \(a_k\) must meet each internal spoke \(qa_i\),
since cutting along it separates \(a_0\) from \(a_k\). For \(0<i<j<k\)
the spoke \(qa_j\), apart from \(q\), lies on the \(a_k\) side of this
cut. To reach it from \(a_0\) the path must already have met \(qa_i\),
unless it reaches both at \(q\). Thus the first intersections \(x_i\)
occur in order. Put \(x_0=a_0,\ x_k=a_k\).
The length of the path is at least
\[
  \sum_{i=0}^{k-1}\bigl(F_i(x_{i+1})-F_i(x_i)\bigr)
  = L_k+\sum_{i=1}^{k-1}\bigl(F_{i-1}(x_i)-F_i(x_i)\bigr)\ge L_k .
\]
This also holds for a path leaving the fan, as the \(F_i\) are
defined on the whole disk. Hence \(g\) and all its subpaths are shortest.

Remove the fan, retaining the path \(g\), and give the remainder
\(Y\) its own path metric (Figure~\ref{fig:1}). Map each point \(x\)
of the fan to the point of \(g\) at arclength
\(\min\{d_X(a_0,x),L_k\}\) from \(a_0\), fixing every point of
\(Y\). The two definitions agree on \(g\) since \(g\) is shortest. For a step of a walk within the fan the
length of the corresponding subpath of \(g\) is at most the length
of the step, by the triangle inequality. Every other step is
unchanged. This gives a nonexpansive retraction of \(X\) onto \(Y\).
All marks are retained, so
\[
 S_Y(P)\le S_X(P),\qquad B_X(P)\le B_Y(P).
\]
The second inequality uses inclusion of the retained labels in \(X\).
The subpolygons beyond the successive sides of \(g\), allowing a
single side as a piece, form a chain joined at vertices. Each has fewer
than \(n\) labels. Lemma~\ref{glue} gives \eqref{target} on \(Y\), a
contradiction.
\end{proof}

\begin{figure}[htbp]
\centering
\noindent\makebox[\linewidth][c]{%
\begin{tikzpicture}[x=1.02cm,y=.9cm,thick,line join=round,
 every node/.style={font=\small}]
\foreach \offset in {0,7.5}{
 \begin{scope}[shift={(\offset,0)}]
 \coordinate (u) at (0,0); \coordinate (v) at (6,0);
 \coordinate (q) at (3,1.8); \coordinate (w) at (3,.42);
 \coordinate (x) at (.80,-1.15); \coordinate (y) at (5.20,-1.15);
 \filldraw[fill=ice,draw=blue] (u)--(x)--(w)--cycle;
 \filldraw[fill=sky,draw=blue] (w)--(y)--(v)--cycle;
 \ifdim \offset pt < 1pt
 \filldraw[fill=sand,draw=ochre] (u)--(q)--(v)--(w)--cycle;
 \draw[ochre] (q)--(w);
 \draw[fill=white,ochre] (q) circle(2.3pt) node[above]{$q$};
 \else
 \node[blue] at (1.25,-.28){$Y_1$};
 \node[blue] at (4.75,-.28){$Y_2$};
 \node[teal] at (1.55,.59){$g$};
 \fi
 \draw[teal,very thick] (u)--(w)--(v);
 \foreach \name in {u,v,x,y} \fill[blue] (\name) circle(2.1pt);
 \node[left,blue] at (u){$a_0$};\node[right,blue] at (v){$a_2$};
 \draw[draw=teal,fill=white] (w) circle(2.3pt) node[below]{$a_1$};
 \end{scope}}
\end{tikzpicture}}
\figline{1}{Removing the fan at \(q\) leaves \(Y_1\) and \(Y_2\) joined at \(a_1\) on the path \(g\).}
\end{figure}

\begin{lem}[Choice of the disk]\label{compact}
Consider all triangulations, markings \(P\) and presentations with
\(n\) labels, \(p_0=0\) and \(S_X(P)\le1\). We can choose a positive
presentation with \(S_X(P)=1\) by making the following choices in order.
\begin{enumerate}
\setlength{\itemsep}{1pt}
\setlength{\parskip}{0pt}
\item Maximize \(B_X(P)\) over the whole family.
\item Among these maximizers take the least number of marks.
\item Subject to both choices maximize
\begin{equation}\label{potential}
 \Phi(p)=\sum_{i\in V}\ab{p_i}^2 .
\end{equation}
\end{enumerate}
\end{lem}
\begin{proof}
Consider any counterexample with \(n\) vertices, \(p_0=0\) and
\(S_X(P)\le1\). The preceding reductions give a positive presentation
with the very same \(p_i\) and marks. A bound on these coordinates
will therefore hold for the original presentation as well.
Fix a mark \(j\), put \(o=p_j\) and choose \(q\) so that
\(\ab{p_q-o}\) is as large as possible. Expanding
\(\ab{p_i-o}^2\le\ab{p_q-o}^2\) gives
\[
  2\dotp{o-p_q}{p_i-p_q}\ge\ab{p_i-p_q}^2.
\]
Taking \(w=o-p_q\) in Lemma~\ref{caps} shows that \(q\) is marked. It follows that
\(\ab{p_i-o}\le\ab{p_q-o}\le d_X(q,j)\le1\) for every \(i\).
Since \(p_0=0\), all the coordinates satisfy \(\ab{p_i}\le2\).

There are finitely many triangulations and markings. For each of them
the orientation conditions and \(S_X(P)\le1\) are closed. Imposing the
bounds \(\ab{p_i}\le2\) therefore gives a compact set. It contains a
counterexample normalized to \(S_X(P)=1\), so the maximum of \(B_X(P)\)
there exceeds \(2/\sqrt3\). Any presentation with \(S_X(P)\le1\)
attaining or exceeding this value is a counterexample and so satisfies
the same coordinate bounds. Rescaling gives \(S_X(P)=1\) at the
maximum. There are finitely many possible numbers of marks. For the
least of these occurring at the maximum we again have a compact set,
on which \(\Phi\) attains its maximum. The flips used to remove
degenerate faces preserve all three choices.
\end{proof}

\hd{4}{The Steiner tree and its variations}
Fix a disk and a marking as in Lemma~\ref{compact}, and from now on
write \(m=\card P\) for this minimum number of marks. Put
\(R=B_X(P)>2/\sqrt3\). For any set \(Q\) of at least two labels,
\(S_X(Q)>0\) since the presentation is positive and the distance
between two distinct labels is a lower bound. Mark \(Q\) and rescale
by \(1/S_X(Q)\). The first choice gives \(B_X(Q)\le R S_X(Q)\).
For \(2\le\card Q<m\) the inequality is strict by the second choice,
since equality would give a maximizer with fewer marks.
For \(\card Q\le1\) both costs vanish.

\begin{lem}\label{full}
There is a minimum tree whose \(m\) leaves are the marks. Its other
\(m-2\) vertices are interior trivalent junctions with angles
\(120^\circ\). Every edge has positive length and develops straight.
No shortest path between the ends of an edge passes through a third
vertex label.
\end{lem}
\begin{proof}
Take a reduced tree of length \(S_X(P)=1\) as in Section~\ref{sec:2}.
Contract any edges of length zero and suppress any remaining unmarked
vertices of degree two. Realize each edge by a shortest path in \(X\).
If a tree vertex lies at an unmarked label, or a shortest path for
an edge passes through one, we may mark that label, subdividing
the edge there if necessary. This keeps \(S_X\le1\) and
increases \(B_X\) strictly by \eqref{insert}, contradicting maximality.

Suppose a mark has degree at least two. Divide the branches there
into two nonempty groups, retaining the mark in both parts. Each
branch contains a further mark, since we pruned all unmarked leaves.
The resulting trees have lengths \(s_1,s_2\) and mark sets \(P_1,P_2\)
with \(2\le\card{P_i}<m\). Both costs \(B_X(P_i)\) use the same
distances on \(V\). Hence \eqref{split} gives
\[
 R\le B_X(P_1)+B_X(P_2)
 < R\big(S_X(P_1)+S_X(P_2)\big)\le R(s_1+s_2)=R.
\]
Thus all marks are leaves. The point of keeping \(V\) fixed is that
a chain used to compute \(B_X(P_1)\) may still pass through vertices
marked only in \(P_2\), and conversely. Compare de Wet's
Assumption~7.7 and the discussion in \cite[Section~7.4]{dewet}.

Now suppose some shortest path for a tree edge passes through a third
label. Use this path for the edge. By the first paragraph the label
must be marked, so it is already a vertex of the tree. Subdividing
the edge at this mark and identifying the two occurrences creates
a cycle. We can delete an edge of positive length from the cycle,
contrary to minimality. It follows from Section~\ref{sec:2} that
every edge develops to a segment.

The usual angle argument for a planar Steiner minimal tree
\cite{gp} applies in a disk or a half-disk about an unmarked junction.
Suppose two incident edges make an angle \(\theta<120^\circ\).
Fix a point on each edge close to the junction. Move the common end
of the two short segments a small distance along the angle bisector
and join it to the old junction. The right derivative at zero of the
sum of the three lengths is
\(1-2\cos(\theta/2)<0\). The construction stays in the chart, including
in a half-disk. Thus at least three rays require a full disk and there
are exactly three, at angles \(120^\circ\). If there are \(k\) junctions, the degree sum gives
\(m+3k=2(m+k-1)\). Hence \(k=m-2\) and there are \(2m-3\) edges.
\end{proof}

\begin{lem}[Linear variations]\label{linear}
There is a space \(W\) of developed label velocities of dimension at
least \(2n-4\), with \(w_0=0\), such that for each \(w\in W\) and
all sufficiently small \(t\) of either sign, \(p_i+t w_i\) gives a
positive presentation \(X_t\) of the same triangulation with
\(S_{X_t}(P)\le1\).
\end{lem}
\begin{proof}
There are \(m\ge3\) leaves. Root the tree at a marked leaf \(r\)
and orient the edges away from \(r\). Start with two free coordinates
for the velocity \(w_i\) of each label \(i\). At a leaf use the velocity
of its mark. Work back towards \(r\). Once the two children of a
junction have velocities \(b,c\), let \(u,v\) be the unit directions
from the junction to these children. The lines \(b+\R u\) and
\(c+\R v\) meet in a unique point, since the directions make an
angle of \(120^\circ\). Take this point as the junction velocity.
It depends linearly on \(b,c\) and keeps both child edges parallel
to their original directions.

In this way the \(m-2\) junctions account for \(2(m-2)\) of the
\(2m-3\) edges without imposing any condition on the label velocities.
Only the edge from \(r\) to its neighbour \(z\) remains. Write \(v_x\)
for the velocity at a tree vertex \(x\), and \(u_e\) for the unit
direction of an oriented edge \(e=xy\). Parallelism at the root and
constancy of the total length give the two scalar equations
\[
 \det(u_{rz},v_z-w_r)=0,\qquad
 \sum_{e=xy}\dotp{u_e}{v_y-v_x}=0 .
\]
An unmarked label occurs in neither equation. Fixing \(w_0=0\) costs
two further scalar equations, whether or not label 0 is marked.
For the common kernel \(W\) we therefore have
\[
 \dim W\ge 2n-1-1-2=2n-4 .
\]
We make no further deduction for rotations.

For small \(t\) of either sign all face orientations remain positive.
Each developed edge vector is a positive multiple of \(u_e\), since it
is parallel to \(u_e\) and its original length \(\ell_e\) is positive.
Its length is therefore exactly \(\ell_e+t\dotp{u_e}{v_y-v_x}\).

We must still locate the moving junctions in the disk. A point of
the plane may have several inverse images, and we need the one near
the original junction. Keep the abstract disk fixed and write
\(p_t,d_t\) for its new development and distance.

Let \(z\) be a junction. Choose \(\epsilon>0\) so small that every
label is at distance greater than \(27\epsilon\) from \(z\).
In a flat neighbourhood of \(z\) choose three points at distance
less than \(\epsilon\) from \(z\) whose images form a triangle
containing \(p(z)\) in its interior. For small \(\ab t\) these
distance bounds still hold in \(d_t\), and the triangle formed by
the new images contains \(p(z)+t v_z\) in its interior.

For any two points within \(9\epsilon\) of \(z\) in \(d_t\), the
distance between them is at most \(18\epsilon\). A path through a
label has length greater than \(36\epsilon\). Thus \eqref{through}
is impossible and the distance equals the Euclidean distance between
the images. A shortest path joining two of the three chosen points
stays within \(3\epsilon\) of \(z\) and develops to a side of the
triangle. Join each point of this path to the third chosen point by
a shortest path. These paths have length at most \(4\epsilon\), so
they too stay within \(9\epsilon\) of \(z\) and develop to segments.
The segments cover the triangle. In particular there is a point
\(z_t\) near \(z\) with \(p_t(z_t)=p(z)+t v_z\), and
\(d_t(z,z_t)=\ab{p_t(z)-p(z)-t v_z}\to0\).

For each old tree edge \(xy\) and each label \(i\) distinct from its
ends, Lemma~\ref{full} gives
\[
 d_X(x,y)<d_X(x,i)+d_X(i,y).
\]
These finitely many inequalities persist for \(x_t,y_t\), by the
continuity in Section~\ref{sec:2} and the convergence just proved. A
marked endpoint stays at its own label. Since \eqref{through} is
excluded, the distance between the ends of each new edge equals its
developed length. Since the changes in length sum to zero, the new tree
has length 1 and \(S_{X_t}(P)\le1\).
\end{proof}

\hd{5}{The active edges}
Let \(H\) be the graph on \(V\) whose edges, called \emph{active}, are given by
\[
 ij\in E(H)\quad\Longleftrightarrow\quad
 i\ne j\ \text{ and }\ d_X(i,j)=b_V(i,j).
\]
Thus \(ij\) is active if there is no chain from \(i\) to \(j\) with
every step shorter than \(d_X(i,j)\). These are precisely the edges
belonging to at least one minimum spanning tree on \(V\) for \(d_X\).
Indeed, deleting an edge of such a tree gives a cut across which
there is no shorter edge. Conversely, for an active pair \(ij\) take
the cut given by the component of \(i\) using only shorter edges.
If a minimum spanning tree does not contain \(ij\), add it and remove
an edge crossing the cut on the old path from \(i\) to \(j\). The cost cannot increase.

For planar polygons the noncrossing property of this union of trees
was proved by Ivanov and Tuzhilin~\cite[Corollary~2.38]{inner}.
In his argument for surfaces, de Wet~\cite[Section~7.3]{dewet} uses
both noncrossing and rigidity of the union. We prove these properties
in the marked disk, where the development may overlap itself.

\begin{lem}[Noncrossing pairs]\label{chords}
An active edge \(ij\) has \(d_X(i,j)=\ab{p_i-p_j}\). Two active pairs
cannot alternate in the cyclic boundary order. Thus \(H\) is contained
in a triangulation of the abstract polygon and has at most \(2n-3\) edges.
\end{lem}
\begin{proof}
A shortest path joining an active pair cannot pass through a third
label, since this would give a chain with two strictly shorter steps.
It therefore develops to a segment. If it meets the interior of a
boundary side, it must follow that side in the local half-disk and
hence be the side itself. Otherwise only its endpoints lie on the
boundary.

Suppose four distinct endpoints alternate. Place the boundary vertices
in cyclic order on a circle and extend the map affinely over each
triangle. This gives a homeomorphism of the abstract disk onto a
convex polygon. Neither pair is a boundary side. The two paths are
simple arcs, since they are shortest, and their open parts lie in
the interior. Join the first arc to one of the boundary arcs between
its ends. By the Jordan curve theorem the resulting simple closed
curve separates the plane. Just inside the polygon along the chosen
boundary arc we are inside the curve, and along the other boundary
arc we are outside. The second path joins these two sides and cannot
meet the boundary in its open part. It must therefore meet the first
path in the disk.

A meeting point is interior to both paths. They cannot be collinear
there, since straight continuation in flat charts would give an endpoint
of one in the open part of the other. Let \(a\) be the endpoint nearest
to the intersection, at distance \(h\). Write \(u,v\) for the distances
from the intersection to the ends \(b,c\) of the other edge.
Straightening both corners locally gives
\[
 d_X(b,a)<u+h\le u+v,\qquad d_X(c,a)<v+h\le u+v .
\]
This bypasses \(bc\) by shorter edges, a contradiction. Complete the
noncrossing pairs in the convex drawing by inserting missing sides and
triangulating the remaining regions. The count is \(n+(n-3)\).
\end{proof}

\begin{prop}[Rigidity]\label{rigid}
The active graph is a triangulation in the cyclic order and all its
edges have the same length.
\end{prop}
\begin{proof}
Let \(e=\card{E(H)}\), let \(\mathcal L\) be the set of its edge lengths
and put \(q=\card{\mathcal L}\). We show that \(e\ge\dim W+q\),
where \(W\) is the space in Lemma~\ref{linear}. The extra \(q\)
comes from allowing one common change in length for each class of
equal edges. For \(w\in W\) put
\[
 D_{ij}(w)=\frac{(p_i-p_j)\cdot(w_i-w_j)}{\ab{p_i-p_j}}
 \qquad(ij\in E(H)).
\]
By Lemma~\ref{chords} the denominators are positive. We claim that
the following linear map is injective.
\[
 W\times\R^{\mathcal L}\longrightarrow\R^{E(H)},\qquad
 (w,\delta)\longmapsto
 \bigl(D_{ij}(w)-\delta(d_X(i,j))\bigr)_{ij\in E(H)} .
\]
Write \(b=b_V\). Its values belong to \(\mathcal L\cup\{0\}\).
Indeed, in a minimum spanning tree for \(d_X\) on \(V\), let \(l\) be
the length of a longest edge on the path from \(i\) to \(j\), where
\(i\ne j\). The path gives \(b(i,j)\le l\). Deleting this edge gives
a cut across which every edge has length at least \(l\), so
\(b(i,j)=l\). The deleted edge is active.

Take a pair in the kernel. Put \(\delta(0)=0\) and
\(b_t(i,j)=b(i,j)+t\delta(b(i,j))\).
For small \(\ab t\) all ties and strict orders of the finitely many
values of \(b\) are preserved, including zero. Thus \(b_t\) is still
an ultrametric.

Write \(d_t\) for the distance on \(X_t\) of Lemma~\ref{linear}.
For an active pair, projection on the unit vector in the direction
\(p_i-p_j\) gives
\[
 d_t(i,j)\ge\ab{p_i-p_j+t(w_i-w_j)}
 \ge d_X(i,j)+t D_{ij}(w)=b_t(i,j).
\]
For an inactive pair \(i\ne j\) we have \(d_X(i,j)>b(i,j)\), so
\(d_t(i,j)>b_t(i,j)\) for small \(\ab t\) by continuity. Since there
are only finitely many pairs, \(b_t\le d_t\) for all sufficiently
small \(\ab t\). By Section~\ref{sec:2}, the bottleneck distance of
\(X_t\) is the greatest ultrametric bounded above by \(d_t\).
It therefore dominates \(b_t\).

Insert the marks in a fixed order using \eqref{insert}. At every insertion a minimizing label
for \(b\) still minimizes for \(b_t\). Thus
\(\mst(P,b_t)=R+t\lambda\) for some fixed \(\lambda\).
By Lemma~\ref{linear} and maximality,
\[
 R+t\lambda\le B_{X_t}(P)\le R .
\]
Both signs of \(t\) are available, so \(\lambda=0\). The perturbed
presentations are maximizers with unchanged marks. Now
\[
 \Phi(p+tw)+\Phi(p-tw)-2\Phi(p)=2t^2\sum_i\ab{w_i}^2 .
\]
Both terms \(\Phi(p\pm tw)\) are at most \(\Phi(p)\) by the last
choice in Lemma~\ref{compact}. Hence \(w=0\). The kernel equations
then give \(\delta=0\) on every length in \(\mathcal L\).

There is one coordinate of \(\delta\) for each of the \(q\) distinct
lengths and one equation for each of the \(e\) active edges. Injectivity
and Lemmas~\ref{linear} and~\ref{chords} give
\[
 2n-4+q\le\dim W+q\le e\le 2n-3 .
\]
Since \(H\) contains a spanning tree, \(q\ge1\). All the inequalities
must therefore be equalities. Thus \(q=1\) and \(e=2n-3\), so the
completion in Lemma~\ref{chords} adds no edges.
\end{proof}

\hd{6}{The triangular lattice}
The triangulation given by \(H\) need not be the one defining \(X\).
We use it only to locate the developed vertices. Let \(a>0\) be the
common length of the active edges. For any face \(ijk\) of \(H\),
Lemma~\ref{chords} gives
\[
 \ab{p_i-p_j}=\ab{p_j-p_k}=\ab{p_k-p_i}=a .
\]
Thus the three images form an equilateral triangle. The vertices of one such triangle determine a triangular lattice
of spacing \(a\). Across a common side either choice of the third
vertex of the next triangle lies on the same lattice. Since we can
reach every face by passing from one face to an adjacent one, all the
\(p_i\) lie on this lattice. We continue to use the intrinsic metric
of the original disk.

The least distance between distinct labels is \(a\), since a pair
at the least distance is active. Thus every chain between distinct
labels has a step of length at least \(a\). A spanning tree in \(H\)
provides a chain with all steps of length \(a\). Consequently
\(b_V(i,j)=a\) for \(i\ne j\), and \(B_X(P)=a(m-1)\).

For a set of lattice points connected by edges of length \(a\),
the planar estimate is due to Du and Hwang~\cite{dh}. A shorter
proof was given by de Wet~\cite[Theorem~1]{lattice}. In our case
the marks need not be connected by lattice edges, and different
marks can have the same image. In Figure~\ref{fig:2}, for instance,
the angle at \(q\) is \(420^\circ\). The vertices \(v_0,v_6\)
have the same image, as do \(v_1,v_7\). If all four are marked,
we have to count four marks although we see only two lattice points.

\begin{lem}[Lattice estimate]\label{tvlemma}
Let \(X\) be a positive presentation whose developed vertices lie on a
triangular lattice of spacing \(a>0\). Suppose
\(d_X(i,j)\ge a\) for distinct labels. For every nonempty marking \(P\),
\[
 S_X(P)\ge \frac{\sqrt3}{2}a(\card P-1).
\]
\end{lem}
\begin{proof}
Put \(c=\sqrt3\,a/2\), the altitude of an elementary lattice triangle.
We shall assign a function \(\mu_i\) to each label \(i\), equal to
1 there and 0 at all other labels. The estimate we need is that
along any edge of a tree the sum of the positive changes of these
functions is at most the length of the edge divided by \(c\).

For each lattice site \(s\) let \(h_s\) be the continuous function on the
plane that is affine on every elementary triangle, equals 1 at \(s\)
and is zero at all other sites. On a triangle incident to \(s\) this
is the barycentric coordinate at \(s\). Its support is the hexagon
formed by the six triangles at \(s\), so \(h_s(z)=0\) for
\(\ab{z-s}\ge a\).

For any finite set \(F\) of sites, \(c\sum_{s\in F}h_s\) is
1-Lipschitz. On one triangle a change of barycentric coordinates
\((-x-y,x,y)\) gives squared distance \(a^2(x^2+xy+y^2)\).
The change of the unscaled sum is zero or, up to sign, \(x,y,x+y\).
The three estimates follow from
\[
\begin{aligned}
 4(x^2+xy+y^2)-3x^2&=(x+2y)^2,\\
 4(x^2+xy+y^2)-3y^2&=(2x+y)^2,\\
 4(x^2+xy+y^2)-3(x+y)^2&=(x-y)^2 .
\end{aligned}
\]
Subdivide a straight segment at lattice edges to get the global estimate.

The functions \(h_{p_i}\circ p\) alone cannot distinguish labels
with the same image. We therefore put
\[
 \mu_i(x)=
 \begin{cases}
  h_{p_i}(p(x)),&d_X(i,x)<a,\\
  0,&d_X(i,x)\ge a .
 \end{cases}
\]
At a label \(j\) we have \(\mu_j(j)=1\) and \(\mu_i(j)=0\) for
\(i\ne j\). To check continuity, suppose \(d_X(i,x)=a\). A shortest
path from \(i\) to \(x\) cannot pass through another label before
reaching \(x\), since reaching that label already requires length
at least \(a\). The path therefore develops to a segment of length
\(a\), and \(h_{p_i}(p(x))=0\) as required.

If \(i\ne j\) and \(p_i=p_j\), then \(d_X(i,j)>0=\ab{p_i-p_j}\).
By \eqref{through} a shortest path goes through a third label.
Each part has length at least \(a\), so \(d_X(i,j)\ge2a\).
It follows that the open balls of radius \(a\) about \(i\) and \(j\)
are disjoint.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[thick, line join=round, every node/.style={font=\small}]
\begin{scope}[shift={(0,0)}]
 \coordinate (z) at (0,0);
 \foreach \i in {0,...,7}{
   \coordinate (a\i) at ({20+20*\i}:2.75);
 }
 \foreach \i in {0,...,6}{
   \pgfmathtruncatemacro{\j}{\i+1}
   \filldraw[draw=blue,fill=sky] (z)--(a\i)--(a\j)--cycle;
 }
 \filldraw[draw=blue,fill=sand] (z)--(a0)--(a1)--cycle;
 \filldraw[draw=blue,fill=ice] (z)--(a6)--(a7)--cycle;
 \foreach \i in {0,...,7}{
    \fill[blue] (a\i) circle(1.7pt);
    \node[blue] at ({20+20*\i}:3.08) {$v_{\i}$};
 }
 \fill[blue] (z) circle(1.9pt) node[below]{$q$};
 \draw[ochre,very thick] (a0)--(a1);
 \draw[teal,very thick] (a6)--(a7);
 \node[font=\small\sffamily,blue] at (0,-.94){Abstract fan};
\end{scope}
\begin{scope}[shift={(6.9,1.25)}]
 \coordinate (o) at (0,0);
 \foreach \i in {0,...,5}{\coordinate (b\i) at ({60*\i}:1.6);}
 \foreach \i in {0,...,5}{
   \pgfmathtruncatemacro{\j}{mod(\i+1,6)}
   \filldraw[draw=blue,fill=sky] (o)--(b\i)--(b\j)--cycle;
 }
 \filldraw[draw=blue,fill=sand] (o)--(b0)--(b1)--cycle;
 \fill[ice] (o)--(b1)--(1.2,.69282)--cycle;
 \draw[blue] (o)--(b1);
 \draw[ochre,very thick] (b0)--(b1);
 \draw[teal,very thick,dashed] (b0)--(b1);
 \foreach \i in {0,...,5}{\fill[blue] (b\i) circle(1.7pt);}
 \node[right,blue] at (b0){$p_{v_0}=p_{v_6}$};
 \node[above right,blue] at (b1){$p_{v_1}=p_{v_7}$};
 \node[above left,blue] at (b2){$p_{v_2}$};
 \node[left,blue] at (b3){$p_{v_3}$};
 \node[below left,blue] at (b4){$p_{v_4}$};
 \node[below right,blue] at (b5){$p_{v_5}$};
 \fill[blue](o) circle(1.9pt);
 \node[blue] at (-.36,.18){$p_q$};
 \node[font=\small\sffamily,blue] at (0,-2.19){Development};
\end{scope}
\end{tikzpicture}
\figline{2}{Seven equilateral triangles at \(q\). The left drawing
shows the incidences. In the development the first and last triangles
coincide. Although \(p_{v_0}=p_{v_6}\), we have
\(\mu_{v_0}(v_0)=1\) and \(\mu_{v_6}(v_0)=0\).}
\end{figure}

For \(U\subseteq V\) write \(\mu_U=\sum_{i\in U}\mu_i\). We claim
\begin{equation}\label{lipschitz}
 c\,\ab{\mu_U(y)-\mu_U(x)}\le d_X(x,y).
\end{equation}
Fix \(x\) and take \(y\) sufficiently close to \(x\) that
\[
  \{i:d_X(i,x)<a\}\ \subseteq\ \{i:d_X(i,y)<a\}
  \ \subseteq\ \{i:d_X(i,x)\le a\}.
\]
This is possible since \(V\) is finite. Put
\(F=\{p_i:i\in U,\ d_X(i,y)<a\}\). No site occurs twice, by
disjointness of the balls about different labels over the same site.
For both \(z=x\) and \(z=y\) we now have
\(\mu_U(z)=\sum_{s\in F}h_s(p(z))\). This is the definition at \(y\).
At \(x\) the only extra terms on the right come from labels \(i\)
with \(d_X(i,x)=a\), and we have just shown that they vanish. The planar estimate and
\(\ab{p(x)-p(y)}\le d_X(x,y)\) prove \eqref{lipschitz} for such \(y\).

For arbitrary \(x,y\) take a shortest path \(\gamma\) from \(x\)
to \(y\), parametrized by arclength. By continuity there is a largest
\(t\) for which \eqref{lipschitz} holds for \(x,\gamma(t)\).
If \(t<d_X(x,y)\), apply the local estimate at \(\gamma(t)\) to
\(\gamma(t+h)\) for small \(h>0\). Adding the two estimates gives
\[
 c\,\ab{\mu_U(\gamma(t+h))-\mu_U(x)}\le t+h,
\]
contradicting the choice of \(t\). This proves \eqref{lipschitz}.

Let \(T\) be a finite tree connecting the marks. Choose a mark \(r\)
as root and orient the edges away from \(r\). For each edge \(xy\) take
\(U=\{i:\mu_i(y)>\mu_i(x)\}\) in \eqref{lipschitz}. Then
\[
 c\sum_i(\mu_i(y)-\mu_i(x))_+\le d_X(x,y).
\]
Here \(u_+=\max\{u,0\}\). On the path from \(r\) to any vertex \(x\)
of \(T\), the increase in \(\mu_i\) is at most the sum of its positive
increments on the whole tree. Taking the maximum for each \(i\) and
then summing gives
\[
 \card P\ \le\ \sum_i\max_{x\in V(T)}\mu_i(x)
 \ \le\ \sum_i\mu_i(r)+\sum_{xy}\sum_i(\mu_i(y)-\mu_i(x))_+
 \ \le\ 1+\frac{\operatorname{length}(T)}c .
\]
Each mark contributes 1 to the first sum and \(\sum_i\mu_i(r)=1\),
since the root is a mark. No assumption on the sum of the weights
at the other vertices is needed. Taking the infimum proves the lemma.
\end{proof}

For \(N\ge1\) distinct points on a triangular lattice of spacing \(a\),
the same argument gives a Steiner length in the plane of at least
\((\sqrt3/2)a(N-1)\). We simply use the functions \(h_s\) themselves
in the tree estimate, one for each of the \(N\) points.

\begin{proof}[Proof of Theorem~\ref{disk}]
Apply Lemma~\ref{tvlemma} to the original positive presentation. Since
\(B_X(P)=a(m-1)\), it gives \(S_X(P)\ge\lam B_X(P)\), contrary to
the choice of the disk.
\end{proof}

\hd{7}{Lifting a straight segment}
It remains to pass from the disk to the plane. Ivanov and
Tuzhilin~\cite[Theorem~5.1]{immersed} constructed an immersed
polygon for a nondegenerate linear tree. For a full Steiner tree
without crossings or edges of length zero, see also
de Wet~\cite[Lemma~7.5]{dewet}. Here we start with any finite tree
of straight segments. We construct the disk as we follow the
edges of the tree and allow several boundary vertices to have the
same image. We first show how to follow a single segment, including
the case where it passes through a vertex of the disk.

Fix a finite set of points \(\mathcal W\subset\R^2\), which we call
\emph{sites}. A nondegenerate triangle with vertices in \(\mathcal W\)
is \emph{empty} if the closed triangle contains no other site,
even on its sides. We call a positive presentation with at least one
face a \emph{sheet} if every face develops to an empty triangle. It follows that any point
of a sheet which develops to a site is a vertex. There may be several
such vertices for the same site.

An \emph{extension} is obtained by attaching finitely many empty
triangles along boundary edges. We allow zero attachments. Each new triangle
develops on the opposite side of the edge from the old one. Its third
vertex is a new label, even if its site has occurred before. Replacing
one boundary side by two consecutive sides preserves the disk
triangulation. Old points keep their developments, and their distances
cannot increase since all old walks are still available.

\begin{lem}[Choosing an empty triangle]\label{empty}
Suppose \(\mathcal W\) is noncollinear. Every \(A\in\mathcal W\)
belongs to an empty triangle. Also, if \(AB\) is a side of an empty
triangle and a prescribed open half-plane bounded by \(AB\) contains a
site, there is an empty triangle on that side of \(AB\) with base \(AB\).
\end{lem}
\begin{proof}
For the first assertion minimize \(\turn ABC>0\) over \(B,C\in\mathcal W\).
If \(D\) is a further site of this closed triangle, at least one of
its barycentric coordinates at \(B,C\) is strictly between 0 and 1.
Replacing the corresponding vertex by \(D\) multiplies the area by
this coordinate, a contradiction. For the second assertion keep the
base fixed and minimize positive area on the prescribed side. There
is no other site on the base. Any further site in the triangle would
have height strictly between zero and that of the chosen apex.
\end{proof}

\begin{lem}[Local continuation]\label{advance}
Let \(x\) be a point of a sheet, \(X=p(x)\) and
\(Y\in\operatorname{conv}\mathcal W\). In some finite extension
there is a path starting at \(x\) which develops to the straight
segment \(X+t(Y-X)\), \(0\le t\le t_0\), for some \(0<t_0\le1\).
\end{lem}
\begin{proof}
The assertion is immediate for \(X=Y\). Choose an incident face with
positive cyclic order \(ABC\) in development. Its three closed half-plane
inequalities hold at \(X\). By linearity they continue to hold for a
short initial interval unless some directed side, say \(AB\), satisfies
\[
 \turn ABX=0,\qquad \turn ABY<0 .
\]
Call such a side \emph{blocking}. At a vertex two sides may block
at the start. In that case choose either one and name it \(AB\),
keeping the positive cyclic order. Since \(X\) belongs to the closed
triangle \(ABC\), \(x\) lies on the side \(AB\) of this face.
If \(AB\) is an interior edge, pass to the face on the other side.
If it is a boundary edge, we can attach a face on that side
(Figure~\ref{fig:3}). Indeed, since \(Y\) is a convex combination
of sites and \(\turn ABY<0\), some site lies in the open half-plane
to the right of \(AB\). Lemma~\ref{empty} now applies. In either
case denote the third vertex of the next face by \(D\), so that
\(BAD\) is positively oriented.

The reversed side \(BA\) cannot block. If \(X\) is in the open edge,
the other two inequalities are strict at \(X\), so we can advance.
At \(X=A\) only \(AD\) can block next, and at \(X=B\) only \(DB\)
can block next. Thus if \(X\) is the initial vertex of the first
blocking side it remains the initial vertex at every step. The same
holds for the final vertex. We always turn about \(X\) in the same
sense.

Suppose first that \(X=A\) and \(AD\) blocks. Then
\[
 \turn ABD<0,\qquad\turn ADY<0,\qquad\turn ABY<0.
\]
The first and third inequalities put \(D\) and \(Y\) in the same
open half-plane bounded by \(AB\). The second puts \(AD\) strictly
inside the clockwise angle from \(AB\) to \(AY\), of size less than
\(\pi\). Count the sites whose rays from \(A\) lie strictly inside
this angle. On passing to the angle from \(AD\) to \(AY\) we lose
at least the site \(D\).

Now suppose that \(X=B\) and \(DB\) blocks. Then \(\turn DBY<0\), or equivalently
\(\turn BDY>0\). Both \(D\) and \(Y\) lie to the left of \(BA\),
so \(BD\) lies strictly inside the clockwise angle from \(BY\)
to \(BA\). Passing to the angle from \(BY\) to \(BD\) again removes
at least the site \(D\). In either case the count decreases at each
change of blocking side. After finitely many changes we can advance,
including along a side if the segment follows it.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.18cm,y=.95cm,line join=round,thick,
 every node/.style={font=\small}]
\foreach \offset in {0,6.45}{
 \begin{scope}[shift={(\offset,0)}]
 \coordinate (A) at (0,0); \coordinate (B) at (3.8,0);
 \coordinate (C) at (1.3,1.56); \coordinate (D) at (2.9,-1.26);
 \coordinate (E) at (.65,-2.14);
 \filldraw[draw=blue,fill=sky] (A)--(B)--(C)--cycle;
 \filldraw[draw=blue,fill=ice] (B)--(A)--(D)--cycle;
 \draw[ochre,very thick] (A)--(B);
 \ifdim \offset pt < 1pt
   \coordinate (X) at (1.75,0); \coordinate (Y) at (2.34,-.77);
   \draw[teal,dashed] (1.16,.77)--(X);
   \draw[teal,very thick,->] (X)--(Y);
   \fill[blue] (X) circle(1.9pt) node[above right]{$X$};
   \node[teal,right,yshift=1pt] at (Y){$Y$};
   \node[blue,left] at (A){$A$};
 \else
   \filldraw[draw=blue,fill=sand] (A)--(D)--(E)--cycle;
   \draw[ochre,very thick,dashed] (A)--(D);
   \coordinate (Y) at (1.21,-1.55);
   \draw[teal,very thick,->] (A)--(Y);
   \fill[blue] (E) circle(1.8pt) node[below]{$E$};
   \node[teal,right] at (Y){$Y$};
   \node[blue,left] at (A){$X=A$};
 \fi
 \fill[blue] (A) circle(1.8pt);
 \fill[blue] (B) circle(1.8pt) node[right]{$B$};
 \fill[blue] (C) circle(1.8pt) node[above]{$C$};
 \fill[blue] (D) circle(1.8pt) node[below right]{$D$};
 \end{scope}}
\end{tikzpicture}
\figline{3}{On the left the segment continues across \(AB\) into
\(BAD\). On the right \(X=A\) and \(AD\) also blocks the segment.
The site \(D\) lies inside the angle from \(AB\) to \(AY\), but on the
boundary of the smaller angle from \(AD\) to \(AY\). We can continue
towards \(Y\) in the face \(DAE\).}
\end{figure}

\begin{lem}[Segment lift]\label{travel}
Under the hypotheses of Lemma~\ref{advance}, there is a finite extension
and a point \(y\) on it with \(p(y)=Y\) and
\(d(x,y)=\ab{X-Y}\).
\end{lem}
\begin{proof}
Write \(Z(t)=X+t(Y-X)\). A parameter \(t\in[0,1]\) is reachable if
some finite extension contains a point over \(Z(t)\) at distance at
most \(t\ab{X-Y}\) from the image of \(x\). The inequality must be
an equality by development. In particular 0 is reachable.

Although the number of faces can grow with each extension, there
are only finitely many triples of sites. Take a reachable \(s\),
a point over \(Z(s)\) realizing the distance \(s\ab{X-Y}\) and
a face containing that point. Let \(T\) be the triple of sites of
this face. The set
\[
 I_T=\{t\in[0,1]:Z(t)\in\operatorname{conv}T\}
\]
is a closed interval containing \(s\). Its right endpoint is
reachable. Indeed, we can stay in the same face and follow the
segment from \(Z(s)\) to \(Z(\max I_T)\), adding just
\((\max I_T-s)\ab{X-Y}\) to the length.

Thus each reachable parameter is bounded above by a reachable
right endpoint, and only finitely many such endpoints occur. Let
\(t\) be the largest of these reachable endpoints. Fix one extension
and one point over \(Z(t)\) witnessing reachability. If \(t<1\), apply
Lemma~\ref{advance} on this very sheet at that point, with target
\(Y\), and put
\(t'=t+t_0(1-t)\). The old distances cannot increase under extension,
and the additional path has length \(t_0\ab{Z(t)-Y}\). Thus the
point over \(Z(t')\) is at distance at most
\[
 t\ab{X-Y}+t_0\ab{Z(t)-Y}=t'\ab{X-Y}
\]
from the image of \(x\). This makes \(t'>t\) reachable, a
contradiction. Hence \(t=1\).
\end{proof}

\hd{8}{From a planar network to a marked disk}
\begin{proof}[Proof of Theorem~\ref{plane}]
Let \(P\subset\R^2\) be finite with at least two points. Take a
finite connected network of length \(L\) whose vertex set contains
\(P\). Choose a spanning tree of the network, root it at \(A\in P\)
and draw its edges as straight segments. Every point of the tree is
at distance at most \(L\) from \(A\).

We want every terminal to lift to a vertex of the disk, so we take
the terminals as sites. We also need the convex hull of the sites
to contain the entire tree. For this purpose we add three sites
far from the tree. Put
\[
 R_0=\ab A+L,\qquad K=4R_0+1,\qquad
 \mathcal W=P\cup\{(-K,-K),(3K,-K),(-K,3K)\}.
\]
The tree lies in the closed ball of radius \(R_0\) about the origin.
This ball lies in the triangle spanned by the three new sites, since
its points satisfy \(x\ge-K,\ y\ge-K,\ x+y\le2K\).

By Lemma~\ref{empty} we may start with an empty triangle having \(A\)
as a vertex. Proceed outwards from the root. When a vertex has been
lifted, apply Lemma~\ref{travel} from that lift to each of its children
in turn. At a branch we use the same lift of the parent for all the
children. Each time we extend the sheet obtained at the preceding
step. The sheets are therefore nested, and every earlier lift is
still present on the final sheet \(X\). The distance between the ends
of an earlier edge cannot increase. Two edges crossing in the plane
need not meet on the sheet. Thus \(X\) carries a connected network
of length at most \(L\).

Each terminal is a site, so its lift is a vertex of \(X\) by the
definition of an empty triangle. Mark the lift chosen for each
terminal in the tree. Any other vertices over the same terminal
remain unmarked. For the resulting set \(P^*\) of marks we have
\[
 S_X(P^*)\le L.
\]

For the spanning tree estimate we need a map on \emph{all} the
vertices, since the chains in \eqref{bottle} can use any of them.
Define \(f\colon V(X)\to P\) by
\[
 f(i)=
 \begin{cases}
  p_i,&p_i\in P,\\
  A,&p_i\in\mathcal W\setminus P .
 \end{cases}
\]
The restriction to \(P^*\) is a bijection onto \(P\). To prove that \(f\) is
nonexpansive it suffices to check a terminal site \(U\) and one
of the three auxiliary sites \(D\). This is where we use the
choice of \(K\). Since \(\ab D\ge K\) and \(\ab U\le R_0\),
\[
 \ab{U-A}\le2R_0\le \ab D-\ab U\le\ab{D-U}.
\]
Two auxiliary sites both map to \(A\), and for two terminal sites
the assertion follows from \(\ab{p_i-p_j}\le d_X(i,j)\).
Apply \eqref{map} with \(P\) as the entire label set in the plane.
Since all these labels are marked, Section~\ref{sec:2} and
Theorem~\ref{disk} give
\[
 M_{\R^2}(P)=\mst(P,b_P)\le B_X(P^*)
 \le \rat\,S_X(P^*)\le \rat\,L .
\]
Taking the infimum over the original networks gives the desired bound.

For an equilateral triangle of side \(s>0\), every spanning tree has
length \(2s\). The three segments to its centroid each have length
\(s/\sqrt3\), giving total length \(\sqrt3\,s\). The bound just proved
makes this construction optimal. Finally \(M_{\R^2}(P)\) is positive
for \(\card P\ge2\), since it dominates every pairwise distance. Thus
the lower bound \(\sqrt3/2\) on the quotient is attained.
\end{proof}

\Needspace{28\baselineskip}
\begingroup
\setlength{\emergencystretch}{3em}
\renewcommand{\lead}[1]{\par\bigskip\noindent{\sffamily\bfseries\color{blue}#1\par}\nobreak\smallskip\noindent\ignorespaces}
\lead{Formal verification.}
We used Lean~4.19.0~\cite{lean} and Mathlib at tag
\lean{v4.19.0}~\cite{mathlib}. The file \lean{Statement.lean} imports
only Mathlib. In the namespace \lean{SteinerRatio}, it defines
\lean{mst} and \lean{smt} for \(M_{\R^2}\) and \(S_{\R^2}\), counting
each edge once, and states Theorem~\ref{plane} as \lean{TheoremOne}.
The file \lean{Audit.lean} proves this statement as \lean{theorem\_one}.
For every nonempty finite set it also proves that a minimum
spanning tree and a Steiner minimal tree exist.

In \lean{GilbertPollak.lean}, the namespace \lean{GilbertPollak.Surface}
contains \lean{marked\_polygon} for the polygonal case of
Theorem~\ref{disk} with nonempty marks, including degenerate faces.
With no marks both costs are zero by convention. For a segment with
both ends marked, both costs equal its length.

For the segment lift in Lemma~\ref{travel}, Lean uses the fact that
every open half-plane containing \(Y\) contains a site. This follows
from \(Y\in\operatorname{conv}\mathcal W\). The result \lean{Sheet.travel}
gives the upper bound on the distance. Development gives the reverse
inequality.

In Section~\ref{sec:8} we choose one lift per terminal. In Lean,
\lean{Carries.bound} marks every label that belongs to the lifted
network and develops to a terminal. The map on the marks is then
surjective, which suffices for \eqref{map}. The result
\lean{all\_plane\_networks} gives the bound before taking the infimum.
It applies to finite connected networks, counting each occurrence of
an edge. Every such network contains a spanning tree of no greater
length.

The file \lean{Replay.lean} rechecks the safe declarations of the main
module in a fresh environment using the same Lean kernel. The axiom
reports for \lean{theorem\_one} and \lean{marked\_polygon} list only \lean{propext}, \lean{Classical.choice}
and \lean{Quot.sound}. The README in the separate Lean project gives the commands
and lists the Lean declarations corresponding to the numbered results.

\lead{Use of AI tools.}
The research, the programs and a draft of this paper were developed
with the assistance of AI models. The main AI contributions to the proof
came from GPT-6.3~Astra. The author is responsible for the content.

\endgroup
\clearpage
\begingroup\small
\phantomsection
\pdfbookmark[1]{References}{references}

\endgroup

\begin{thebibliography}{99}
\setlength{\itemsep}{4pt plus .5pt minus .2pt}
\setlength{\parskip}{0pt}
\bibitem{bh} M. R. Bridson and A. Haefliger,
\href{https://doi.org/10.1007/978-3-662-12494-9}{\emph{Metric Spaces of Non-Positive Curvature}},
Grundlehren der mathematischen Wissenschaften \textbf{319}, Springer, Berlin, 1999.
\bibitem{cg} F. R. K. Chung and R. L. Graham,
\href{https://doi.org/10.1111/j.1749-6632.1985.tb14564.x}{A new bound for Euclidean Steiner minimal trees},
\emph{Ann. New York Acad. Sci.} \textbf{440} (1985), 328--346.
\bibitem{lean} L. de Moura and S. Ullrich,
\href{https://doi.org/10.1007/978-3-030-79876-5_37}{The Lean 4 theorem prover and programming language},
in \emph{Automated Deduction -- CADE 28}, Lecture Notes in Comput. Sci.
\textbf{12699}, Springer, Cham, 2021, 625--635.
\bibitem{dewet} P. O. de Wet,
\href{https://ir.unisa.ac.za/handle/10500/1981}{\emph{Geometric Steiner minimal trees}},
Ph.D. thesis, University of South Africa, Pretoria, January 2008.
\bibitem{lattice} P. O. de Wet,
\href{https://doi.org/10.5784/24-2-66}{The Steiner ratio for points on a triangular lattice},
\emph{ORiON} \textbf{24} (2008), 185--193.
\bibitem{dh83} D.-Z. Du and F. K. Hwang,
\href{https://doi.org/10.1090/S0002-9947-1983-0697065-3}{A new bound for the Steiner ratio},
\emph{Trans. Amer. Math. Soc.} \textbf{278} (1983), 137--148.
\bibitem{dh} D.-Z. Du and F. K. Hwang,
\href{https://doi.org/10.1007/BF01758755}{A proof of the Gilbert--Pollak conjecture on the Steiner ratio},
\emph{Algorithmica} \textbf{7} (1992), 121--135.
\bibitem{gp} E. N. Gilbert and H. O. Pollak,
\href{https://doi.org/10.1137/0116001}{Steiner minimal trees},
\emph{SIAM J. Appl. Math.} \textbf{16} (1968), 1--29.
\bibitem{gr} J. C. Gower and G. J. S. Ross,
\href{https://doi.org/10.2307/2346439}{Minimum spanning trees and single linkage cluster analysis},
\emph{J. Roy. Statist. Soc. Ser. C} \textbf{18} (1969), 54--64.
\bibitem{innami} N. Innami, B. H. Kim, Y. Mashiko, and K. Shiohama,
\href{https://doi.org/10.1007/s00453-008-9254-3}{The Steiner ratio conjecture of Gilbert--Pollak may still be open},
\emph{Algorithmica} \textbf{57} (2010), 869--872.
\bibitem{immersed} A. O. Ivanov and A. A. Tuzhilin,
\href{https://doi.org/10.1070/IM2008v072n01ABEH002392}{Immersed polygons and their diagonal triangulations},
\emph{Izv. Math.} \textbf{72} (2008), 63--90.
\bibitem{it} A. O. Ivanov and A. A. Tuzhilin,
\href{https://doi.org/10.1007/s00453-011-9508-3}{The Steiner ratio Gilbert--Pollak conjecture is still open
(Clarification statement)},
\emph{Algorithmica} \textbf{62} (2012), 630--632.
\bibitem{inner} A. O. Ivanov and A. A. Tuzhilin,
\href{https://doi.org/10.1070/IM2012v076n02ABEH002581}{The geometry of inner spanning trees for planar polygons},
\emph{Izv. Math.} \textbf{76} (2012), 215--244.
\bibitem{ke} Y. Ke, T. Huang, Y. Shu, D. He, J. Gai, and L. Wang,
\href{https://proceedings.mlr.press/v306/ke26a.html}{Towards solving the Gilbert--Pollak conjecture via large language models},
\emph{Proc. 43rd International Conference on Machine Learning},
Proc. Mach. Learn. Res. \textbf{306} (2026), 56442--56498.
\bibitem{mathlib} The mathlib Community,
\href{https://doi.org/10.1145/3372885.3373824}{The Lean mathematical library},
\emph{Proc. 9th ACM SIGPLAN International Conference on Certified Programs and Proofs},
ACM, 2020, 367--381.
\bibitem{prim} R. C. Prim,
\href{https://doi.org/10.1002/j.1538-7305.1957.tb01515.x}{Shortest connection networks and some generalizations},
\emph{Bell System Tech. J.} \textbf{36} (1957), 1389--1401.
\bibitem{tomar} T. S. Tomar,
The Steiner ratio is at least 0.8564,
Hexagon preprint, version~2, \mbox{12 November 2026}.
\url{https://hexagonmath.org/2611.00379v2}.
\end{thebibliography}
\end{document}